\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Diophantine equations soluble near every proper closed subset},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Diophantine equations soluble near every proper closed subset}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
On a fixed finitely generated subring of \(\Q(S)\), five equations
represent any prescribed computably enumerable set and admit points
near every proper closed subset at every input.
We replace the source set by one containing every nonsquare, then
choose an affirmative input in a suitable arithmetic progression.
A correction to two coefficients of a local expansion preserves
invertibility on the chosen closed subset even when its components
meet.
A single localisation suffices for all five equations, which include
a plane cubic with computable coefficients and a plane quartic
with polynomial coefficients.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} represents computably enumerable
sets by integer equations. Koymans and Pagano~\cite{KP22}
settle undecidability for all infinite rings finitely
generated over the integers. A separate question is whether
a failure of solubility can always be detected in some
proper quotient. For five families over the same ring we
show that every test of this kind can succeed, even if one
also demands a solution on an open neighbourhood.

This note uses the explicit construction
in~\cite[\S452]{Full56}. There \(B=\Z[S,1/F]\) is the
normalisation of \(A\), the polynomial \(J=1+2(qS)^d\)
satisfies \(J^4 B\subseteq A\), and membership in \(A\)
is specified by linear conditions modulo \(J^4 B\).
The point condition over \(A\) is encoded in the second and
third terms of that expansion. We use the cubic, three
resultants and the degree thirteen equation listed below.

\begin{definition}
For a nonzero proper ideal \(I\) of \(A\), a point near
\(V(I)\) means a point over \(A[1/\rho]\) for some
\(\rho\in 1+I\). For \(D\subseteq\mathbb N\) computably
enumerable, fix an index for all nonsquares together with
the squares of elements of \(D\). In the five equations
use this index and the input \(a^2\).
\end{definition}

\begin{restated}{th:fields84}
For each of these equations an \(A\)-point exists exactly
when \(a\in D\). Nevertheless, for every \(a\in\mathbb N\)
and every nonzero proper ideal \(I\subset A\) there is a
single \(\rho\in 1+I\) such that all five equations have
points over \(A[1/\rho]\). In the last equation the fourth
coordinate can be chosen in \(\Z\). The construction with
a specified \(0\ne\eta\in I\) is effective in the input,
the index and \(\eta\).
\end{restated}

Figure~\ref{fig:near84} shows why one such point yields
compatible points through every power of the chosen ideal.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.4em,row sep=1.45em]
 A \arrow[r]\arrow[d]&A[1/\rho]\arrow[d]\\
 A/I^2\arrow[r]&A/I
\end{tikzcd}
\caption{Both paths reduce the coefficients modulo \(I\).
The right-hand map also factors through \(A/I^2\) since
\(2-\rho\) inverts \(\rho\) there.}
\label{fig:near84}
\end{figure}

For example, the input \(a=2\) leads to the square \(4\).
Its translate \(4+10=14\) is an affirmative input, independent
of whether \(2\in D\). In the proof the modulus replacing ten
is chosen to control the common quotient of two ideals.
Compatibility as \(I\) itself varies is a stronger demand,
treated in~\cite[\S457]{Full56}.
\section[All proper specialisations can admit points]{Points near every proper closed subset of the arithmetic base}
\label{sec:fields84}

No finite list of algebraic substitutions can detect the
condition encoded by the ring in Theorem~452.1 of~\cite{Full56}.
Even keeping all orders of contact along one fixed proper
closed subset can lose this condition. We prove this for five
equations, including the one with a fourth coordinate in a
coefficient.

Keep \(A,B,J,M,q,T\) and the jets of \cite[(1306)]{Full56}.
Given a computably enumerable set \(D\subseteq\mathbb N\),
take an index \(i\) for
\[
 W_i=\{e\in\mathbb N:e\text{ is not a square}\}
                         \ \cup\ \{a^2:a\in D\}.
\]
This set meets every infinite arithmetic progression, since
the gaps between consecutive squares tend to infinity.
Use the input \(e=a^2\) in the following equations of
Section~452 of~\cite{Full56}.
\begin{itemize}
\item The plane cubic with the exponential coefficient.
\item The resultants in two, three and four unknowns, of
degrees four, four and five.
\item The degree thirteen equation of Theorem~452.8 of~\cite{Full56}.
\end{itemize}
All degrees in the unknowns are unchanged. The last four
equations continue to have polynomial dependence on \(a\).

\begin{theorem}\label{th:fields84}
For each of these equations an \(A\)-point exists exactly
when \(a\in D\). Nevertheless, for every \(a\in\mathbb N\)
and every nonzero proper ideal \(I\subset A\) there is a
single \(\rho\in 1+I\) such that all five equations have
points over \(A[1/\rho]\). In the last equation the fourth
coordinate can be chosen in \(\Z\). The construction with
a specified \(0\ne\eta\in I\) is effective in the input,
the index and \(\eta\).
\end{theorem}

The first assertion follows from the original equivalences.
For the other assertion we use a point at a nearby affirmative
input to supply a unit and the coefficients of its expansion.
We change the first two coefficients at \(J\) while preserving
the unit on the other components of the specified closed set.

\subsection{Matching two restrictions without comaximality}

\begin{proof}[Proof of Theorem~\ref{th:fields84}]
Write \(\eta=J^\nu g\) with \(g\in B\) coprime to \(J\)
in \(\Q B\), and put \(b=\nu+4\). This factorisation follows
by removing the \(J\)-part in the localisation of the
factorial ring \(\Z[S]\). We have
\[
                 gJ^bB=\eta J^4 B\subseteq\eta A .
\]
There is a positive integer \(m\) prime to \(10q\) in
\begin{equation}\label{eq:join84}
                         MgB+J^b B .
\end{equation}
Indeed, over \(\Q\) the two generators are coprime, so
clearing denominators gives a nonzero integer. In \(B/JB\)
the numbers \(2,q\) are units by \(J=1+2(qS)^d\),
and \(5\) is a unit since \(f_0\equiv25\bmod J\).
These assertions persist modulo \(J^b\) since the kernel
of reduction modulo \(J\) is nilpotent. Thus we can remove
all factors of \(10q\) from the integer in \eqref{eq:join84}.

Take a unit \(U'\in B^\times\) and an element \(U_J\in B\)
whose residue modulo \(J\) is a unit. Provided
\(U_J-U'\in mB\), there exists \(U\in B\) with
\begin{equation}\label{eq:glue84}
             U\equiv U'\pmod{MgB},\qquad
             U\equiv U_J\pmod{J^b B}.
\end{equation}
Write the difference as the sum in \eqref{eq:join84}
and add the first summand to \(U'\). We do not require
comaximal ideals. The element \(U\) is a unit modulo the
product \(MgJ^b B\). A maximal ideal containing the product
contains one of the two factors, and neither has a common
maximal ideal with \(U\). Choose \(D_0\in B\) with
\[
              \rho=UD_0\in1+MgJ^b B\subseteq1+M\eta A.
\]
Thus \(U\) is a unit of \(B[1/\rho]\) and the reductions
in \eqref{eq:glue84} are unchanged by localisation.

We use shifted coordinates such as \(X=X_*+Mx\).
If \(X\in B[1/\rho]\) satisfies the rational linear jet
conditions of \(A\) and \(X\equiv X_*\bmod M\) there, then
\(x\in A[1/\rho]\). Indeed \(x\in B[1/\rho]\), and its
jet satisfies the same conditions after subtracting the
constant and dividing by \(M\) over \(\Q\).
Multiplying by a power of \(\rho\) clears denominators
without changing this jet, since \(\rho\equiv1\bmod J^4B\).
This proves the assertion by \(A=B\cap\Q A\).

In each application take \(e'\in W_i\) in a prescribed
residue class through \(e\), and write \(w=w(i,e)\),
\(w'=w(i,e')\). We choose exponents \(n_j\) for the
indicated affirmative row of the quadratic list in
Section~452 of~\cite{Full56}, with \(n_0=1\). As there,
\[
       U'=\prod_j f_j^{n_j},\qquad L=6\sum_j n_j T^{s_j}.
\]
If \(u'\) denotes the residue of \(U'\) modulo \(J\), then
\[
               U'\equiv u'(1+JL+J^2L^2/2)\pmod{J^3B}.
\]
This holds for negative powers as well, since the normalised
quadratic expansion is multiplicative in the linear coefficient.
The half squares are integral polynomials because \(6\mid L\).

\smallskip\noindent
\emph{Plane cubic.}
Use the first row with \(n_1=w'\), \(n_2=n_3=0\),
\(u'=25\cdot4^{w'}\), and put \(u=25\cdot4^w\).
Choose \(e'\equiv e\) modulo the order of four modulo
\(mq\). Then \(u'\equiv u\bmod m\) and also modulo \(M\),
since both numbers are even. Take
\[
       U_J=U'+(u-u')(1+JL+J^2L^2/2).
\]
Its residue \(u\) is a unit modulo \(J\). Apply
\eqref{eq:glue84} and take
\[
              t=U-u,\qquad X=t^2/U,\qquad Y=tX .
\]
These give the plane cubic identically. Their residues
modulo \(M\) are the affirmative residues because both
\(U,u\) retain the corresponding residues of \(U',u'\).
The expansions modulo \(J^4\) are \(uJ^2L^2\) and
\(u^2 J^3 L^3\), respectively. The quadratic list and
\(n_2=n_3=0\) give precisely the required linear conditions.
The shifted coordinates belong to \(A[1/\rho]\).

\smallskip\noindent
\emph{The three resultants.}
Write \(u=100,\ c=Mw,\ c'=Mw'\), and take \(e'\equiv e\bmod m\).
Use the third row with \(n_1=n_2=1,\ n_3=c'\).
Here \(u'=u\). Set
\[
              U_J=U'+(c'-c)u^2J^2L^2/2 .
\]
Again \eqref{eq:glue84} applies. For \(t=U-u\), expansion gives
\[
 X=t^2(1+ct)/U\equiv uJ^2L^2+c'u^2J^3L^3\pmod{J^4}.
\]
Thus \(X\) has exactly the affirmative jet although its
formula uses the prescribed input \(c\). For the plane
resultant take \(Y=t^4/U\). In higher dimensions set
\[
        V=X(J^4-1),\qquad W=0,\qquad Y=t^3/U+tV ,
\]
omitting \(W\) in three variables. In all cases \(Y\)
vanishes modulo \(J^4\). When present \(V\) has the jet of
\(-X\) and is divisible by \(M\), since \(J\equiv1\bmod M\).
As \(c,c'\equiv0\bmod M\) and \(U\equiv U'\bmod M\),
the shifted residues are the required ones. The same \(U\)
is a common root in the resultant, and all the unshifted
unknowns belong to \(A[1/\rho]\).

\smallskip\noindent
\emph{The fourth variable in a coefficient.}
The divisor condition requires an additional adjustment.
Use \(P,d_*\) of Lemma~452.6 of~\cite{Full56}. For each prime
\(\pi\mid m\) other than \(d_*\), put
\[
                  j_\pi=1+v_\pi(P(w,1)).
\]
Here \(P(w,1)\) is a nonzero integer. Choose a nonsquare
\(e'\equiv e\) modulo the product of these \(\pi^{j_\pi}\).
Take a prime \(r\) sufficiently large for the lemma at \(w'\)
and satisfying
\[
              r\equiv7\bmod d_* ,\qquad
              r\equiv1\bmod \pi^{j_\pi}
                            \quad(\pi\mid m,\ \pi\ne d_*).
\]
This is possible by Dirichlet's theorem. Set
\[
 z=(r-7)/d_*,\qquad p=P(w,r),\qquad p'=P(w',r).
\]
Both coefficient values are positive. For each indicated
\(\pi\ne d_*\) they are congruent to \(P(w,1)\) modulo
\(\pi^{j_\pi}\), so their orders agree. At \(d_*\) both
are congruent to \(-7\). Hence \(p/\gcd(p,p')\) is
coprime to \(m\). Choose a positive integer \(\lambda\)
divisible by this quotient and congruent to one modulo \(m\).
In particular
\[
                         j_0=\lambda^2p'/p\in\Z .
\]

Use the second affirmative row with \(n_1=1,\ n_2=p'\),
\(n_3=0\), and \(u'=u=100\). Take
\[
 U_J=U'+u\big((\lambda-1)JL+(\lambda^2-1)J^2L^2/2\big).
\]
This satisfies the matching condition. The expansion of \(U\)
through order two now has \(\lambda L\) in place of \(L\).
Let
\[
 \begin{aligned}
   t&=U-u,\qquad X=t^2/U,\qquad Y=t(X+V),\\
   v&=-216u j_0 J^2 T^{s_1+s_2}/M,\qquad V=Mp v.
 \end{aligned}
\]
The polynomial \(v\) is in \(B\) since \(T=qS\) and \(M=2q\).
Its quadratic coefficient uses only the untested pair
\((1,2)\), its cubic coefficient is zero, and it passes
the coupled test in~\cite[(1306)]{Full56}. Thus \(v\in A\).
The coordinate \(X\) has jet \(u\lambda^2J^2 L^2\)
modulo \(J^4\). It passes the tests by homogeneity of the
quadratic list and \(n_3=0\). The jet of \(Y\) begins in
degree three in \(J\). At \(T^h\) the two contributions
to its cubic coefficient are
\[
           1296u^2\lambda^3 p'
           \quad\text{and}\quad -1296u^2\lambda p j_0 .
\]
They cancel. Indeed the first comes from the three distinct
indices \(0,1,2\) in \(L^3\), and the second uses index zero
in \(L\). There is no carry since \(d>3s_m\).
As \(V\equiv0\bmod M\), the residues of \(X,Y\)
are those of the construction with \(w=1\) in the plane cubic.
Finally \(H=(X+V)^2(t^2-XU)=0\) identically.
This gives the requested point using the actual \(p\), with
no claim that \(p\) divides the affirmative exponent \(p'\).

Multiply the finitely many denominators \(\rho\) obtained
above to get a common one in \(1+I\). All the choices are
effective. In particular one can find a nonsquare \(e'\)
in each required progression, search for the integral witnesses
of its affirmative quadratic row, and enumerate the identities
in \(B\) used in matching the restrictions.
\end{proof}

\begin{corollary}\label{cor:fields84}
For every input the equations have points modulo every
nonzero proper ideal \(I\) of \(A\), compatible through all
powers of that fixed ideal. They have points in the
\(I\)-adic completion and in the profinite completion over
all ideals of finite index. Any finite list of homomorphisms
from \(A\) with nonzero kernels admits one common tuple
per equation in \(A\) whose images solve it in every target.
This includes all finite lists of algebraic specialisations.
\end{corollary}
\begin{proof}
The image of \(\rho\) is a unit modulo \(I^k\) for all
\(k\), with inverse given by truncating the geometric
series in \(1-\rho\). These inverses are compatible.

For the profinite assertion choose such a compatible family
once for each maximal ideal of finite index, using \(I\) equal
to that maximal ideal. Each quotient by a finite-index ideal
is a finite Artinian ring, so its radical is nilpotent.
Thus the ideal contains a product of powers of finitely many
distinct maximal ideals of finite index. Use the chosen
families modulo these powers and apply the Chinese remainder
theorem. The resulting point modulo the given ideal is
independent of the choice of product, by passing to the
union of the two prime lists with the larger powers.
This also gives compatibility under reduction.

For a finite list of homomorphisms take the intersection of
the kernels,
which contains their nonzero product since \(A\) is a
domain. Lift each solution modulo this intersection
coordinate by coordinate to \(A\). A homomorphism to a
ring of algebraic numbers has nonzero kernel since
\(J^4\in A\) is transcendental over \(\Q\) whereas
its image satisfies a nonzero integral polynomial.
\end{proof}

For example, in the coefficient calculation take \(m=7\),
\(w=2\), \(w'=51\) and \(r=279359827596255001\).
This prime meets both residue conditions and the size bound.
Here \(p\nmid p'\). The least positive \(\lambda\) obtained
by multiplying \(p/\gcd(p,p')\) by its least positive inverse
modulo seven has 242 bits. The test in
\path{checks/check_fields84.py} verifies the cancellation
of the two nonzero cubic coefficients and the other jet
identities. For the matching step it uses the smaller model
\(J=1+MS,\ g=S+1,\ b=8\), where the two restrictions meet
at \(S=-1\) modulo \(29\). These tests concern the finite
arithmetic and do not evaluate the universal quadratic list.

The theorem allows \(\rho\) and the points to depend on the
ideal. It does not assert compatibility over the inverse
system of all nonzero ideals at once.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}